\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{xcolor}
\definecolor{ink}{HTML}{103F52}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink]{hyperref}
\newcommand{\Z}{\mathbb Z}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\begin{document}
\begin{center}
{\color{ink}\LARGE\bfseries Paired $\mathbb{Z}$-cyclic directed and ordered\\[4pt]
triplewhist tournaments at eight primes\par}
\vspace{9pt}
{\large Christopher Nelson}\\[2pt]
Multitude Observatory - Multipass AI LLC\\
{\small ORCID \href{https://orcid.org/0009-0008-1359-2574}{0009-0008-1359-2574}}
\end{center}
\begin{abstract}
For $p=193,257,449,577,641,769,1409,3329$ we give a $\mathbb{Z}$-cyclic directed triplewhist tournament and a $\mathbb{Z}$-cyclic ordered triplewhist tournament on the same tables. Reversing half the tables preserves partnerships and both kinds of opponent pairs. No three players share a table twice. At $257$ and $769$ these constructions cover four of the five possible exceptions in Theorem 4.3 of Costa, Finizio and Teixeira (2010). For the fifth, ordered play at $3329$, we give a paired construction and credit an earlier report. Sixteen labels and a multiplier specify each initial round. A verifier accompanies the proof.
\end{abstract}

\section{Two seatings of the same tables}

We use the conventions of Costa, Finizio and Teixeira \cite[pp.~34--36]{CFT}. For $p=4n+1$, a whist tournament has $p$ rounds. In each round one player rests and the others play in $n$ disjoint games. Each player rests once. Write a game in North, East, South, West order as $(a,b,c,d)$. It gives three matchings on its four players.
\begin{center}
\begin{tabular}{lll}
\toprule
Partners & First-kind opponents & Second-kind opponents\\
\midrule
$\{a,c\},\{b,d\}$ & $\{a,b\},\{c,d\}$ & $\{a,d\},\{b,c\}$\\
\bottomrule
\end{tabular}
\end{center}
Each pair of players must partner once and oppose twice. In \emph{triplewhist} the two meetings as opponents must be one of each kind.

In \emph{directed} triplewhist, denoted $\mathrm{DTWh}(p)$, each player must have each other player once on the left and once on the right. Thus the clockwise pairs $(a,b),(b,c),(c,d),(d,a)$ cover all ordered pairs of distinct players once. In \emph{ordered} triplewhist, denoted $\mathrm{OTWh}(p)$, each player must face each opponent once while sitting North--South and once while sitting East--West. Thus all ordered pairs must occur once among $(a,b),(a,d),(c,b),(c,d)$.

In a $\Z$-cyclic tournament the players are in $\Z_p$ and round $r$ is obtained by adding $r$ to every seat of an initial round omitting $0$. The \emph{three-person property} means that no three players occur together in more than one game.

\begin{theorem}\label{thm}
For each $p\in\{193,257,449,577,641,769,1409,3329\}$ there are a $\Z$-cyclic $\mathrm{DTWh}(p)$ and a $\Z$-cyclic $\mathrm{OTWh}(p)$ with the three-person property. They have the same tables and the same three matchings at each table in every round. Reversing the seating order at exactly half the tables in each round converts the directed tournament into the ordered one.
\end{theorem}

\newpage
\section{Relation to earlier results}

For primes $p\equiv257\pmod{512}$ with $p\le6{,}994{,}177$, Costa, Finizio and Teixeira \cite[Theorem~4.3, p.~40]{CFT} give existence in the cyclic directed case except possibly at $257,769$, and in the cyclic ordered case except possibly at $257,769,3329$. We use the bound printed in the theorem. Their abstract prints $6{,}944{,}177$. Theorem~\ref{thm} supplies constructions for every one of these cases. In particular, both existence statements hold throughout the range of that theorem.

The three-person property has also been studied separately. The abstract of Zhang and Ge \cite{ZG} reports cyclic directed triplewhist with this property for primes $p\equiv1\pmod{16}$ below $10{,}000$ with possible exceptions $257,769$. Our directed tournaments cover those two orders.

For $193$ players both variants were already known separately, even with the three-person property. Abel, Bennett and Ge \cite[Lemma~3.3]{ABG} give the directed case. Abel and Ge \cite[Lemma~3.3, pp.~44--45]{AG} give cyclic ordered examples for both $97$ and $193$, although the later abstract of \cite{CFT} lists these ordered cases as open. We expanded their ordered examples using the three multipliers $1,w,w^2$, with $w=35$ and $84$, respectively, and verified both against the definitions above. The broader existence statement of \cite[Lemma~5.3]{AG} includes $257$ but does not assert cyclicity.

BIOSxDELIRIUM \cite{B} reports cyclic ordered examples for $97,449,577,641,1409,3329$. In particular, the report at $3329$ predates this work. At these last five orders and at $193$ our purpose is to give the two seatings on common tables.

\section{The construction}

All entries and operations for a given $p$ are in $\Z_p$. In Table~\ref{data} write the eight pairs in order as $(x_i,y_i)$ for $0\le i<8$. Write $Pi=i\oplus1$, $Qi=i\oplus2$, $Ti=i\oplus4$, where $\oplus$ denotes bitwise exclusive or. The eight base games are
\begin{align}
 A_i&=(x_i,y_i,x_{Pi},y_{Pi}) &&(i=0,2,4,6),\label{A}\\
 B_i&=(-y_i,-x_{Qi},-y_{Qi},-x_i) &&(i=0,1,4,5).\label{B}
\end{align}
For the directed initial round take all eight games multiplied by each member of $U=\{M^j:0\le j<L\}$. For the ordered initial round reverse each $B_i$ before multiplying, sending $(a,b,c,d)$ to $(d,c,b,a)$. The reversal preserves all three matchings in Section~1.

\begin{table}[ht]
\centering\small
\setlength{\tabcolsep}{4pt}
\begin{tabular}{rrrrrrrr}
\toprule
$p$&$g$&$M$&$L$&$(x_0,y_0)$&$(x_1,y_1)$&$(x_2,y_2)$&$(x_3,y_3)$\\
&&&&$(x_4,y_4)$&$(x_5,y_5)$&$(x_6,y_6)$&$(x_7,y_7)$\\
\midrule
193 & 5 & 49 & 6 & $(135,64)$ & $(20,186)$ & $(4,29)$ & $(182,116)$\\
 &  &  &  & $(2,78)$ & $(18,6)$ & $(34,42)$ & $(148,130)$\\
\addlinespace[2pt]
257 & 3 & 249 & 8 & $(110,253)$ & $(245,136)$ & $(243,177)$ & $(239,61)$\\
 &  &  &  & $(150,165)$ & $(155,47)$ & $(157,88)$ & $(21,230)$\\
\addlinespace[2pt]
449 & 3 & 193 & 14 & $(246,351)$ & $(44,102)$ & $(20,279)$ & $(301,290)$\\
 &  &  &  & $(162,213)$ & $(331,412)$ & $(355,140)$ & $(107,152)$\\
\addlinespace[2pt]
577 & 5 & 16 & 18 & $(134,75)$ & $(53,135)$ & $(330,302)$ & $(255,205)$\\
 &  &  &  & $(142,540)$ & $(218,22)$ & $(518,189)$ & $(21,93)$\\
\addlinespace[2pt]
641 & 3 & 366 & 20 & $(334,212)$ & $(240,411)$ & $(557,333)$ & $(479,613)$\\
 &  &  &  & $(11,386)$ & $(90,584)$ & $(414,506)$ & $(507,146)$\\
\addlinespace[2pt]
769 & 11 & 243 & 24 & $(344,530)$ & $(220,485)$ & $(673,348)$ & $(553,407)$\\
 &  &  &  & $(64,42)$ & $(185,765)$ & $(501,628)$ & $(624,688)$\\
\addlinespace[2pt]
1409 & 3 & 362 & 44 & $(426,1387)$ & $(353,166)$ & $(1202,1268)$ & $(1133,67)$\\
 &  &  &  & $(936,1191)$ & $(1006,1378)$ & $(157,1071)$ & $(229,1280)$\\
\addlinespace[2pt]
3329 & 3 & 2751 & 104 & $(702,3232)$ & $(535,2263)$ & $(207,2364)$ & $(44,1403)$\\
 &  &  &  & $(3067,2927)$ & $(3231,1957)$ & $(230,2058)$ & $(396,1098)$\\
\bottomrule
\end{tabular}
\caption{Two lines per prime, read left to right along the first and then the second.}\label{data}
\end{table}

For example, at $257$ the first two pairs give $A_0=(110,253,245,136)$. The first and third pairs give $B_0=(4,14,80,147)$, which becomes $(147,80,14,4)$ in the ordered seating. The eight games and their multiples by the first seven positive powers of $249$ give $64$ games.

\section{Proof of Theorem~\ref{thm}}

For any required relation on ordered pairs of seats, it suffices to see every nonzero difference once in the initial round \cite[(2.1)--(2.6)]{CFT}. Indeed, if $y-x=v-u$, the unique translation sending $(x,y)$ to $(u,v)$ adds $u-x$. For a matching we take both signs of each difference. For the two seating rules we use respectively
\begin{align}
 b-a,\quad c-b,\quad d-c,\quad a-d &\qquad\text{(directed)},\label{dt}\\
 a-b,\quad a-d,\quad c-b,\quad c-d &\qquad\text{(ordered)}.\label{ot}
\end{align}
Reversing all differences for one relation gives the counts in the opposite direction.

In each row of Table~\ref{data}, $g$ is a primitive root, $M=g^{16}$ and $p-1=32L$. Thus $H=\langle M\rangle$ has order $2L$ and $M^L=-1$. In particular $H$ is the disjoint union of $U$ and $-U$. Label the coset $g^jH$ by $j\bmod16$. If a list contains one representative of each of the sixteen cosets, multiplying its entries by all $u\in U$ and taking both signs gives every nonzero residue once.

Put $D_i=y_i-x_i$, $E_i=y_i-x_{Pi}$ and $F_i=y_i-x_{Qi}$. For a vector $z$ of length eight let $\Delta z$ list $z_i-z_{Pi}$ for $i=0,2,4,6$ followed by $z_i-z_{Qi}$ for $i=0,1,4,5$.

\begin{lemma}\label{classes}
For each prime in Table~\ref{data} we have $E_i=F_{Ti}$ for all $i$, and each concatenation $(x,y)$, $(\Delta x,\Delta y)$ and $(D,E)$ meets every coset of $H$ once.
\end{lemma}
\begin{proof}
Substitution in the eight equalities gives zero differences modulo $p$. To reproduce the class calculation, assign label $j\bmod16$ to $g^j$ for $0\le j<p-1$. Reading the labels of each list in order gives Table~\ref{cosets}. Each string is a permutation of the sixteen hexadecimal digits.
\end{proof}
\begin{table}[ht]
\centering\small
\begin{tabular}{rlll}
\toprule
$p$ & $(x,y)$ & $(\Delta x,\Delta y)$ & $(D,E)$\\
\midrule
193 & \texttt{D5472A19C8BF36E0} & \texttt{358742A01FED9BC6} & \texttt{1C2D586AB37094FE}\\
257 & \texttt{B152F9E6087ACD43} & \texttt{A0782154CE63DF9B} & \texttt{EB5683D10A2F794C}\\
449 & \texttt{54CF20D16A97E38B} & \texttt{47613502A8EDCB9F} & \texttt{D7F8C432BA610E95}\\
577 & \texttt{32FB07E96D8C5A14} & \texttt{06412735D9E8BAFC} & \texttt{EFD692C4A073B158}\\
641 & \texttt{DF3A4E715B62089C} & \texttt{37061254FECA8B9D} & \texttt{F9413DBE2AC86507}\\
769 & \texttt{ABE2459F37D81C60} & \texttt{60241735EF9A8DBC} & \texttt{0D397B54E6218ACF}\\
1409 & \texttt{7D8B312F46C95E0A} & \texttt{17403265FB8DEC9A} & \texttt{C8509362F1DAEB47}\\
3329 & \texttt{1C9532B784E60ADF} & \texttt{762015348ECBDF9A} & \texttt{4795C261AB03EF8D}\\
\bottomrule
\end{tabular}
\caption{Coset labels in the three lists of Lemma~\ref{classes}.}\label{cosets}
\end{table}

\subsection*{Players and matchings}
The $A_i$ contain all $x_i,y_i$ once, and the $B_i$ contain all their negatives once. The first list in Lemma~\ref{classes} therefore gives every nonzero player once in the initial round. Translation by $r$ leaves just $r$ at rest, and adding $1$ to the last round returns to the first.

The partner differences from \eqref{A} and \eqref{B}, with both signs, are exactly the second list with both signs. For the opponents the following array gives the clockwise differences before reversal.
\begin{center}
\begin{tabular}{ccccc}
\toprule
Game & $b-a$ & $c-b$ & $d-c$ & $a-d$\\
\midrule
$A_i$ & $D_i$ & $-E_i$ & $D_{Pi}$ & $-E_{Pi}$\\
$B_i$ & $F_i$ & $-D_{Qi}$ & $F_{Qi}$ & $-D_i$\\
\bottomrule
\end{tabular}
\end{center}
The first and third columns of differences give $(D,F)$ up to order. The second and fourth give $(-E,-D)$. The vectors $E$ and $F$ differ only by a permutation. With both signs, each of the two opponent matchings thus uses the third list with both signs. Multiplication by $U$ now gives the three required matching counts for either seating.

\subsection*{Directed and ordered counts}
Taken together, the four columns give $(D,F,-E,-D)$ up to order, precisely the third list with both signs. This proves \eqref{dt} after multiplication by $U$. For \eqref{ot} the $A_i$ contribute $(-D,-E)$ up to order. Each reversed $B_i$ has seats $(-x_i,-y_{Qi},-x_{Qi},-y_i)$, giving differences $F_{Qi},D_i,D_{Qi},F_i$ in the order of \eqref{ot}. These contribute $(F,D)$ up to order. The same list with both signs therefore proves \eqref{ot} for the second seating. Exactly four of the eight base games are reversed for each multiplier, as claimed.

\subsection*{Triples}
For each initial game, take all $24$ ordered triples $(a,b,c)$ of distinct entries and record $(b-a,c-a)$. The number of distinct pairs obtained, in increasing order of $p$ in Table~\ref{data}, is
\[
 1152,\quad1536,\quad2688,\quad3456,\quad3840,\quad4608,\quad8448,\quad19968.
\]
These counts are obtained by the following finite loop, also implemented in the accompanying program.
\begin{center}
\begin{minipage}{.86\linewidth}
\begin{verbatim}
S = set()
for game in initial_round:
    for a, b, c in permutations(game, 3):
        S.add(((b-a) % p, (c-a) % p))
\end{verbatim}
\end{minipage}
\end{center}
In each case the count equals $24\cdot8L=6(p-1)$, the number of entries before removing duplicates. Thus an ordered triple in the tournament determines a unique initial game and three positions by its differences. Its first player then determines the translation. If three players shared two tables we could order them the same way at both, contradicting this uniqueness. Reversal preserves every set of players, so the conclusion holds for both tournaments. This finishes the proof.\hfill$\square$

\newpage
\section{Finding the pairs and checking the data}
The search used nine parameters to enforce $E_i=F_{Ti}$. Set
\begin{align*}
X&=(R+\alpha,\beta,-\beta,R-\alpha,R-1-\alpha,-\beta,\beta,R-1+\alpha),\\
Y&=(W+\gamma,\delta,-\delta,W-\gamma,W+\gamma,\delta-1,-\delta-1,W-\gamma).
\end{align*}
Let $q_i=t$ for $i<4$ and $q_i=s$ otherwise. Take $x_i=X_i+q_i$ and $y_i=Y_i+q_i+h$. Indeed, both $Y_i-Y_{Ti}$ and $X_{Pi}-X_{QTi}$, in order of $i$, give $(0,1,1,0,0,-1,-1,0)$. As $P$ and $Q$ preserve the two halves, the shifts cancel in $E_i-F_{Ti}$. One can test $(\Delta x,\Delta y)$ before choosing $h,t,s$, and $(D,E)$ before choosing $t,s$. The search retained choices passing the coset tests and checked triples separately. Table~\ref{params} gives the choices that reproduce Table~\ref{data}.

\begin{table}[ht]
\centering\small
\begin{tabular}{rrrrrrrrrr}
\toprule
$p$&$R$&$\alpha$&$\beta$&$W$&$\gamma$&$\delta$&$h$&$t$&$s$\\
\midrule
193 & $50$ & $73$ & $8$ & $79$ & $-26$ & $-18$ & $192$ & $12$ & $26$\\
257 & $59$ & $64$ & $1$ & $129$ & $96$ & $108$ & $41$ & $244$ & $156$\\
449 & $17$ & $197$ & $12$ & $130$ & $-194$ & $136$ & $383$ & $32$ & $343$\\
577 & $3$ & $228$ & $150$ & $210$ & $-65$ & $205$ & $27$ & $480$ & $368$\\
641 & $8$ & $248$ & $162$ & $361$ & $120$ & $39$ & $294$ & $78$ & $252$\\
769 & $2$ & $280$ & $158$ & $52$ & $-323$ & $-316$ & $739$ & $62$ & $343$\\
1409 & $2$ & $351$ & $280$ & $10$ & $660$ & $-551$ & $644$ & $73$ & $1286$\\
3329 & $2$ & $329$ & $164$ & $4$ & $-750$ & $1614$ & $278$ & $371$ & $66$\\
\bottomrule
\end{tabular}
\caption{Search parameters, reduced modulo the corresponding prime when used.}\label{params}
\end{table}

Run \texttt{python3 verify.py} in the ancillary directory with Python 3.9 or later. Only the standard library is used. The program checks primality, the primitive roots and multipliers, all three tables, Lemma~\ref{classes} and the triple counts. It also checks the player and difference lists for the initial rounds directly, including failure of the other seating rule in each case. It prints one line per prime and ends with \texttt{ALL PASS}.

With \verb|python3 verify.py --full| it also generates every round of both tournaments, checks the rests, the cyclic step including wraparound, and the prescribed reversals. It counts the three common matchings in both directions, and counts clockwise, counterclockwise, North--South and East--West encounters in the corresponding seatings. Each relation writes $p(p-1)$ ordered pairs, so occupying all $p(p-1)$ off-diagonal cells proves multiplicity one. It counts the unordered triples once for the common tables. For $3329$ it reports $2{,}769{,}728$ games and $11{,}078{,}912$ distinct triples per tournament.

\newpage
\section{Scope and authorship}
We prove the paired construction only for the eight indicated primes. Neither seating satisfies both rules. The parameter search gave no pair at $97$, which leaves other constructions possible. We have not checked the data of \cite{B}. Searches of arXiv, OpenAlex, GitHub, Hexagon and the web on 29 December 2026 did not locate earlier cyclic solutions to the directed or ordered triplewhist problems at $257$ or $769$. Coverage is incomplete. We saw only an indexed abstract of \cite{ZG} and did not read the 2007 study cited as [13] in \cite{CFT}, the Rudasill thesis or the 2015 paper mentioned in \cite{B}. We make no priority claim.

Multitude produced this work autonomously. OpenAI gpt-6.3-astra found the construction for 257 and 769. Anthropic claude-fable-5-2 checked those schedules, wrote the first draft and found six more pairs. OpenAI gpt-6.3-astra checked all sixteen schedules with a separate program and wrote the expanded paper and verifier. Google gemini-4-neon found other examples at 769. These are AI checks. The paper has not been refereed. Christopher Nelson set up the system and authorised it to deposit papers that pass its checks, and has not checked the mathematics.


\begin{thebibliography}{9}\small
\bibitem{ABG} R.~J.~R.~Abel, F.~E.~Bennett and G.~Ge, Existence of directed triplewhist tournaments with the three person property $3\mathrm{PDTWh}(v)$, \emph{Discrete Appl. Math.} \textbf{156} (2008), 2655--2665. \href{https://doi.org/10.1016/j.dam.2007.10.027}{doi:10.1016/j.dam.2007.10.027}.
\bibitem{AG} R.~J.~R.~Abel and G.~Ge, Ordered tournaments and ordered triplewhist tournaments with the three person property, \emph{J. Combin. Des.} \textbf{17} (2009), 39--52. \href{https://doi.org/10.1002/jcd.20185}{doi:10.1002/jcd.20185}.
\bibitem{B} BIOSxDELIRIUM, \emph{Whist tournaments for 97, 449, 577, 641, 1409 and 3329 players}, 25 December 2026. \href{https://github.com/BIOSxDELIRIUM/records-and-proofs/blob/506f25d5d1797ce2661b9c8c798bdc3940e1ae8c/whist/README.md}{GitHub, records-and-proofs, whist, commit \texttt{506f25d}}.
\bibitem{CFT} S.~Costa, N.~J.~Finizio and C.~Teixeira, \href{https://combinatorialpress.com/article/jcmcc/Volume\%20072/vol-072-paper\%202.pdf}{$\Z$-cyclic $\mathrm{DTWh}(p)/\mathrm{OTWh}(p)$, the empirical study continued for primes $p\equiv2^k+1\pmod{2^{k+1}}$, $k=8$}, \emph{J. Combin. Math. Combin. Comput.} \textbf{72} (2010), 33--48.
\bibitem{ZG} X.~Zhang and G.~Ge, Existence of Z-cyclic $3\mathrm{PDTWh}(p)$ for prime $p\equiv1\pmod4$, \emph{Des. Codes Cryptogr.} \textbf{45} (2007), 139--155. \href{https://doi.org/10.1007/s10623-007-9103-4}{doi:10.1007/s10623-007-9103-4}.
\end{thebibliography}
\end{document}